\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.19in,top=.98in,bottom=1in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{23,68,99}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Dylan Souvage},
 pdftitle={Ultra-log-concavity of a signed sum over ordered compositions}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\CO}{\mathcal C}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\qq}[1]{[#1]_q}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Ultra-log-concavity of a signed sum\\[4pt]over ordered compositions\par}
\vspace{12pt}
{\large Dylan Souvage\par}
\vspace{4pt}
{\small School of Information, University of California, Berkeley\\
\href{mailto:dsouvage@berkeley.edu}{\texttt{dsouvage@berkeley.edu}}\par}
\vspace{5pt}
{\small January 2027}
\end{center}
\begin{abstract}
Jesper M. Moller asked whether certain alternating sums over ordered
compositions are log-concave for prime powers $q$. We prove
ultra-log-concavity for every integer $q\ge2$. For compositions of
$m\ge2$, put $Q=q^{\binom m2}$. After division by $\binom Qd$ the
sequence increases strictly until $d=Q/q+1$ and is constant thereafter.
We determine all equality cases. The proof uses a recurrence for
tuples with repetitions at small indices and a sign estimate for
second differences at large indices. The degree is $Q$, yet the generating polynomial has at most
$m(m-1)+1$ real zeros counted with multiplicity. We classify the real-rooted
cases. The results are formalized in Lean~4.
\end{abstract}

\section{The sequence}

Write $\CO_m$ for the ordered compositions of $m$, including the empty
composition when $m=0$. Fix an integer $q\ge2$ and put
\[
 \qq i=1+q+\cdots+q^{i-1},\qquad
 f_i=\prod_{j=1}^i\qq j,\qquad
 C_i=\binom i2,\qquad Q=q^{C_m}.
\]
We use $\qq 0=0$ and $f_0=1$. For $c=(c_1,\dots,c_k)\in\CO_m$ let
\[
 b(c)=\sum_{i=1}^k C_{c_i},\quad
 X_c=q^{C_m-b(c)},\quad
 w_c=(-1)^{m-k}\frac{f_m}{f_{c_1}\cdots f_{c_k}}\,q^{b(c)}.
\]
The identity $C_{i+j}=C_i+C_j+ij$ gives $1\le X_c\le Q$.
Our object is the sequence
\begin{equation}\label{eq:S}
 S_d=\sum_{c\in\CO_m} w_c\binom{X_c}{d},\qquad d\ge0,
\end{equation}
with $\binom nd=0$ for $d>n$. We first work over the rationals.

Moller~\cite{moller} asked whether $S_d^2\ge S_{d-1}S_{d+1}$ for
prime powers $q$. In that case he identifies $S_d$ with the number of
$d$-element subsets of $\mathrm{SL}_m(\mathbf F_q)$ generating a
$p$-subgroup, where $p$ is the characteristic. Our proof uses only
the sum~\eqref{eq:S}. We normalize by the binomial coefficients at
the largest possible upper index. This is the normalization in
ultra-log-concavity of order $Q$~\cite{liggett}.

\begin{theorem}\label{thm:main}
For every $m\ge0$ and every integer $q\ge2$, the sequence starts at
$S_0=1$, is positive through $S_Q$, and vanishes for $d>Q$.
It satisfies $S_d^2>S_{d-1}S_{d+1}$ for $1\le d\le Q$.

For $m\ge2$, put $Y=Q/q$ and $H_d=S_d/\binom Qd$ for $0\le d\le Q$.
Then
\begin{equation}\label{eq:flat}
 H_0=1,\quad H_1=Q,\quad H_j<H_{j+1}\ (0\le j\le Y),\quad
 H_j=f_m\quad(Y<j\le Q).
\end{equation}
For every $1\le d<Q$,
\begin{equation}\label{eq:ulc}
 H_d^2\ge H_{d-1}H_{d+1},\qquad
 \text{with equality exactly when }d>Y+1 .
\end{equation}
\end{theorem}

In Moller's example $(m,q)=(3,2)$ the normalized values are
\[
  1,\quad 8,\quad 15,\quad 19,\quad \tfrac{103}{5},\quad
  21,\quad 21,\quad 21,\quad 21 .
\]
The plateau begins at $d=5$. It has a direct explanation.
Only the all-ones composition has $X_c=Q$, and its weight is $f_m$.
Every other composition has $X_c\le Y$. The difficult part is
controlling the cancellation before this plateau.

Taylor~\cite{taylor} reported checks of ordinary log-concavity for
$2\le m\le8$ and $1\le d<100$ using polynomials in $q$.
An earlier formal proof~\cite{lean} established strict log-concavity
using two estimates and fourteen finite calculations. Here a quantitative
bound for ordered tuples gives~\eqref{eq:ulc} through $d=m-2$.
For $d\ge\max(2,m-1)$ the second difference of $H$ cancels the largest term,
leaving a family of $m-1$ equal negative terms that controls the sign.
The ranges meet without a table of exceptions.

Petrov~\cite{petrov} also raised the question of real-rootedness.
Section~\ref{sec:roots} shows that it fails already for $m=3$ and
$q=2$, and gives the complete list of real-rooted cases.

\section{What changes when repetitions are allowed}

Write $T_d=\sum_c w_c X_c^d$ for the signed count of ordered tuples. The dependence on $d$
takes a simple form if we set
\[
 F_m(x)=\sum_{c\in\CO_m}(-1)^{m-\ell(c)}
       \frac{x^{b(c)}}{\prod_i f_{c_i}},\qquad
 x_d=q^{1-d},
\]
where $\ell(c)$ denotes the number of parts. In fact,
\begin{equation}\label{eq:T}
 T_d=f_m Q^d F_m(x_d).
\end{equation}
Separating the first part of the composition yields $F_0(x)=1$ and
\begin{equation}\label{eq:rec}
 F_m(x)=\sum_{j=1}^{m}(-1)^{j-1}\frac{x^{C_j}}{f_j}F_{m-j}(x)
 \qquad(m\ge1).
\end{equation}

\begin{lemma}\label{lem:start}
For every $m\ge0$ one has $F_m(q)=1/f_m$ and $F_m(1)=q^{C_m}/f_m$.
In particular $S_0=T_0=1$ and $T_1=Q^2$.
\end{lemma}

\begin{proof}
For $(s,u)=(q,1)$ or $(1,q)$ and $m>0$, the identity we need is
\begin{equation}\label{eq:qsum}
 \sum_{j=0}^{m}(-1)^j
 \frac{s^{C_j}u^{C_{m-j}}}{f_j f_{m-j}}=0.
\end{equation}
This is the finite $q$-binomial theorem at $z=1$ \cite[Eq.~17.2.35]{dlmf},
with a reversal of indices for the second choice. For a direct proof,
multiply by $\qq m$ and write
$\qq m=s^j\qq{m-j}+u^{m-j}\qq j$
in each summand. The contribution of the first term at index $j$
cancels that of the second at index $j+1$, since $C_j+j=C_{j+1}$.
Both boundary contributions are zero. Now \eqref{eq:qsum} is exactly
the recurrence \eqref{eq:rec} for $F_m(s)=u^{C_m}/f_m$, after moving
the term with $j=0$ to the other side. This proves both evaluations
by induction. Equation~\eqref{eq:T} gives the last assertions.
\end{proof}

\subsection{Bounding the successive ratios}

When the denominator is positive write
\[
 r_m(x)=\frac{F_m(x)}{F_{m-1}(x)}\qquad(m\ge1).
\]
The useful feature of this ratio is that its distance from one
admits bounds uniform in $m$.

\begin{lemma}\label{lem:ratio}
Let $0<x\le1/q$ and $\alpha=x/(q+1)$. Then all $F_m(x)$ are
positive, $r_1(x)=1$, and for $m\ge2$,
\begin{equation}\label{eq:bound}
 1-\tfrac43\alpha\ \le\ r_m(x)\ \le\ 1-\tfrac{19}{20}\alpha.
\end{equation}
One can replace $4/3$ by $9/7$, and by $9/8$ if $\alpha\le1/12$.
\end{lemma}

\begin{proof}
The initial values $F_0=F_1=1$ start a simultaneous induction on
positivity and~\eqref{eq:bound}. Fix $m\ge2$. Since $\alpha\le1/6$,
all preceding ratios lie in $[7/9,1]\subset[3/4,1]$. Put
\[
 B_j=\frac{x^{C_j}}{f_j}F_{m-j}(x)\qquad(1\le j\le m).
\]
For $2\le j<m$,
\[
 \frac{B_{j+1}}{B_j}
 =\frac{x^j}{\qq{j+1}\,r_{m-j}(x)}
 \le\frac{1/4}{7\cdot(3/4)}=\frac1{21}.
\]
Pairing successive terms gives
$\tfrac{20}{21} B_2\le B_2-B_3+\cdots+(-1)^m B_m\le B_2$,
also for $m=2$ when the sum is just $B_2$. Since $B_1=F_{m-1}(x)$,
division in~\eqref{eq:rec} gives
\[
 \frac{20}{21}\frac{\alpha}{r_{m-1}(x)}
 \le 1-r_m(x)\le \frac{\alpha}{r_{m-1}(x)}.
\]
Together with $20/21>19/20$, the bounds on $r_{m-1}$ give
\eqref{eq:bound}, hence positivity at $m$. For the refinements,
use $r_{m-1}\ge7/9$ in the right-hand inequality, or
$r_{m-1}\ge1-(4/3)(1/12)=8/9$ when applicable.
\end{proof}

\begin{proposition}\label{prop:T}
For all $m\ge0$, $T_d>0$ and $T_{d+1}\ge QT_d$ for $d\ge0$.
For $d\ge1$ one also has $T_{d-1}T_{d+1}\le T_d^2$.
\end{proposition}

\begin{proof}
Fix $m\ge2$ and put $r_d^*=r_m(x_d)$ for this proof.
We first check monotonicity and log-concavity of $r_d^*$.
By Lemma~\ref{lem:start} the first two values are
\[
 r_0^*=\frac1{\qq m},\qquad
 r_1^*=\frac{q^{m-1}}{\qq m}\le\frac q{q+1}.
\]
The bound on $r_1^*$ follows from the last two terms of $\qq m$.
At $d=2$ the lower bound in~\eqref{eq:bound} is at least $q/(q+1)$
since $4/(3q)\le1$. At each later step $\alpha$ falls by a factor
$q$, and $4/(3q)\le19/20$ compares the new lower bound with the
preceding upper bound.

For log-concavity there are three cases. At $d=1$,
$\qq m\le m q^{m-1}\le q^{2(m-1)}$, since $m\le2^{m-1}$.
Thus $(r_1^*)^2\ge r_0^*\ge r_0^*r_2^*$.

At $d=2$ and $q\ge3$, the first refinement in Lemma~\ref{lem:ratio}
gives
\[
 (r_2^*)^2\ge
 \left(1-\frac9{7q(q+1)}\right)^2
 \ge 1-\frac{18}{7q(q+1)}\ge\frac{q}{q+1}\ge r_1^*r_3^* .
\]
For $q=2$ the upper bound on $r_3^*$ supplies the missing margin,
\[
 (r_2^*)^2\ge (1-9/42)^2
 >\tfrac23(1-19/240)\ge r_1^*r_3^* .
\]

For $d\ge3$ write $\alpha=x_d/(q+1)\le1/12$. The second
refinement and the upper bounds at the two neighbors give
\begin{align*}
 (r_d^*)^2-r_{d-1}^*r_{d+1}^*
 &\ge (1-9\alpha/8)^2
    -(1-19q\alpha/20)(1-19\alpha/(20q))\\
 &=\left(\tfrac{19}{20}(q+q^{-1})-\tfrac94\right)\alpha
    +\left(\tfrac{81}{64}-\tfrac{361}{400}\right)\alpha^2>0,
\end{align*}
because $q+q^{-1}\ge5/2$.

Finally $F_m(x_d)=\prod_{i=1}^m r_i(x_d)$, with $r_1(x_d)=1$.
Multiplication preserves both inequalities for positive sequences,
and the empty product handles $m=0$. Restoring $f_m Q^d$
in~\eqref{eq:T} proves the proposition.
\end{proof}

For $m\ge2$ and $d\ge1$ we can quantify this gap. Keep the factor $r_2(x)=1-x/(q+1)$ separate. Its exact gap is
\[
 r_2(x_d)^2-r_2(x_{d-1})r_2(x_{d+1})
 =\frac{(q-1)^2}{(q+1)q^d}\ \ge\ \frac{1}{3q^d}.
\]
Here $3(q-1)^2\ge q+1$ and $0<r_2(x_d)\le1$. Applying ordinary
log-concavity to the other factors therefore gives
\begin{equation}\label{eq:gap}
 T_{d-1}T_{d+1}\le \left(1-\frac{1}{3q^d}\right)T_d^2 .
\end{equation}

\section{Forbidding repetitions}

For an integer $n\ge0$ let $\fall{n}{k}=k!\binom nk$ denote the
falling factorial. To pass from $T_d$ to $S_d$, define
\[
 U_{k,p}=\sum_{c\in\CO_m} w_c\fall{X_c}{k}X_c^p,\qquad k,p\ge0.
\]
Then $U_{0,p}=T_p$ and $U_{k,0}=k!S_k$. The following estimate has
the same form as a bound obtained by counting colliding pairs of
positions in a tuple. Applying such a bound before summation would
fail to respect the signs of $w_c$.

\begin{lemma}\label{lem:collision}
If $C_k\le Q$, then for every $p\ge0$,
\begin{equation}\label{eq:collision}
 0\le T_{p+k}-C_k T_{p+k-1}\le U_{k,p}\le T_{p+k},
\end{equation}
where the subtracted term is omitted for $p=k=0$.
\end{lemma}
\begin{proof}
The factorization of the falling factorial gives the exact identity
\[
 U_{k+1,p}=U_{k,p+1}-kU_{k,p}.
\]
Induct on $k$ starting with equality at $k=0$. If $C_{k+1}\le Q$,
then $C_k\le Q$. The induction hypothesis gives the upper bound
$U_{k+1,p}\le U_{k,p+1}\le T_{p+k+1}$. It also gives
\[
 U_{k+1,p}\ge T_{p+k+1}-C_kT_{p+k}-kT_{p+k}
           =T_{p+k+1}-C_{k+1}T_{p+k}.
\]
The last difference is nonnegative by Proposition~\ref{prop:T}.
\end{proof}

\begin{proposition}\label{prop:small}
For $1\le d\le m-2$, $H_d>0$ and $H_d^2>H_{d-1}H_{d+1}$.
\end{proposition}
\begin{proof}
The size relation needed here is
\begin{equation}\label{eq:room}
 3d^2 q^d<Q.
\end{equation}
Indeed $3d^2<2^{C_{d+1}+1}$ for $d\ge1$. It holds at $d=1$.
Increasing $d$ by one multiplies the left side by at most four
and the right side by $2^{d+1}\ge4$. Now use
$C_m\ge C_{d+2}=d+C_{d+1}+1$ and $q\ge2$.

Write $B_j=U_{j,0}=\fall Qj H_j$. Since $C_{d+1}\le d^2<Q$,
Lemma~\ref{lem:collision} applies at all three indices. In particular
$B_{d-1}\le T_{d-1}$ and $B_{d+1}\le T_{d+1}$ are nonnegative, and
\[
 B_d\ge T_d-C_dT_{d-1}\ge (1-C_d/Q)T_d>0 .
\]
Dividing out the falling factorials costs one additional factor.
By $(d-1)(Q-d)\ge0$ we have $1/(Q-d+1)\le d/Q$, whence
\begin{align*}
 \frac{Q-d}{Q-d+1}B_d^2
 &\ge \left(1-\frac{1}{Q-d+1}\right)(1-C_d/Q)^2 T_d^2\\
 &\ge \left(1-\frac{d+2C_d}{Q}\right)T_d^2
  = \left(1-\frac{d^2}{Q}\right)T_d^2\\
 &> \left(1-\frac{1}{3q^d}\right) T_d^2
 \ \ge\ T_{d-1}T_{d+1}\ \ge\ B_{d-1}B_{d+1}.
\end{align*}
The last line uses~\eqref{eq:room} and~\eqref{eq:gap}.
Dividing by $\fall Q{d-1}\fall Q{d+1}$ gives the strict inequality for $H$.
\end{proof}

\section{Second differences after normalization}

Assume $m\ge2$. The summand with $X_c=Q$ is constant after
normalization. Taking a second difference eliminates it and separates
the terms with a single part of size two.

\begin{proposition}\label{prop:diff}
If $1\le k\le Y$ and $m\le k+2\le Q$, then
\[
 H_k+H_{k+2}<2H_{k+1}.
\]
For $Y<k\le Q-2$ there is equality.
\end{proposition}

\begin{proof}
Fix $0\le k\le Q-2$ and let $D_c=\prod_i f_{c_i}$.
For $1\le X\le Q$ put $a_X(j)=\fall Xj/\fall Qj$.
Two applications of $\fall X{k+1}=(X-k)\fall Xk$ give
\begin{equation}\label{eq:diff}
 \fall Q{k+2}\bigl(a_X(k)-2a_X(k+1)+a_X(k+2)\bigr)
 =\fall Xk\fall{Q-X}2.
\end{equation}
It holds even when $X\le k$. Call $e=m-\ell(c)$ the defect of $c$.
The sign of the second difference of $H$ is therefore the sign of
\[
 \sum_{c\in\CO_m}(-1)^e M_c,\qquad
 M_c=\frac{q^{b(c)}}{D_c}\fall{X_c}k\fall{Q-X_c}2.
\]
The common positive factor $f_m$ has been removed. Defect zero
contributes nothing. There are $m-1$ compositions of defect one,
each with a single two and all other parts equal to one.
For each of them $b=1$, $D_c=q+1$ and $X_c=Y$, so the signed
contribution is $-A$, where
\[
 A=\frac{q}{q+1}\fall Yk\fall{Q-Y}2 .
\]
For $1\le k\le Y$ and $k+2\le Q$ this is positive, since
$Y\le Q/2$ and $Q\ge3$.

We claim that for $e\ge2$ and $k\ge1$,
\begin{equation}\label{eq:mass}
 (q+1)q^{k-1}M_c\le5A .
\end{equation}
Write $b=b(c)$ and $X=X_c$. Each part $i$ satisfies
$C_i\ge i-1$ and $f_i\ge(q+1)^{i-1}$. Consequently $b\ge e\ge2$
and $D_c\ge(q+1)^2$. Since $Xq^{b-1}=Y$,
\[
 q^{(b-1)k}\fall Xk\le\fall Yk,\qquad
 q^{b+k-1}\fall Xk\le q\fall Yk .
\]
The first inequality follows by comparing factors when $k\le X$,
and the left side is zero otherwise. The second uses
$(b-2)(k-1)\ge0$. A composition of defect at least two has $m\ge3$,
so $Q\ge8$. Thus
\[
 \fall{Q-X}2\le Q(Q-1)\le \tfrac54 Q(Q-2)
 \le 5\fall{Q-Y}2,
\]
using $Q-Y\ge Q/2$. Combining the bounds proves~\eqref{eq:mass}.

A composition corresponds to the set of gaps left uncut among
$m-1$ gaps. Exactly half of these subsets have even cardinality.
Of those, one is the empty set. Discarding negative terms of defect
at least three leaves the upper bound
\begin{equation}\label{eq:count}
 \sum_c(-1)^eM_c\le
 \left(\frac{5(2^{m-2}-1)}{(q+1)q^{k-1}}-(m-1)\right) A.
\end{equation}
When $k\ge1$ and $k+2\ge m$ the coefficient of $A$ is strictly
negative. For $m=2$ its first term vanishes. For $m=3,4$ the
required comparisons are $5<6$ and $15<18$. For $m\ge5$ use
$(q+1)q^{k-1}\ge3\cdot 2^{m-3}$ and $10<3(m-1)$.
This proves the strict part. If $k>Y$, all three terms of $H$
equal $f_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $m=0,1$ the sequence is $1,1,0,\ldots$.
For $m=2$ its normalization on $0,\ldots,q$ is
$1,q,q+1,\ldots,q+1$. Here $q^2>q+1$, and the claims follow directly.

Take $m\ge3$. Since $Q\ge8$ and $Y\le Q/2$, we have $H_{Q-1}=H_Q$.
Proposition~\ref{prop:diff} shows that $H_{k+1}-H_k$ is
nonincreasing in $k$ from $k=m-2$ onward, so it is nonnegative
there. Proposition~\ref{prop:small} gives positivity through $m-2$,
and hence $H$ is positive everywhere on its support.

Proposition~\ref{prop:small} gives strict log-concavity through
$d=m-2$. This range lies below $Y+1$ since $C_m\ge m-1$ and
$2^{m-2}\ge m-2$.
For $m-1\le d<Q$ and $d\le Y+1$, apply
Proposition~\ref{prop:diff} with $k=d-1$ and the arithmetic--geometric
mean inequality. For $d>Y+1$ all three normalized values coincide.
This proves~\eqref{eq:ulc}.

The ratios $H_{j+1}/H_j$ are nonincreasing, and the last ratio
is one. Strictness at $d=j+1$ gives $H_{j+1}/H_j>1$ whenever
$j\le Y$. Lemma~\ref{lem:start} supplies the first two values.
Finally, multiplication by the strictly log-concave sequence
$\binom Qd$ gives strict log-concavity of $S$ in the interior.
At $d=Q$ the right neighbor vanishes and $S_Q=f_m>0$.
\end{proof}

\section{Real zeros of the generating polynomial}\label{sec:roots}

\begin{theorem}\label{thm:roots}
For $m\ge1$ and $q\ge2$, the polynomial
$P(t)=\sum_{d=0}^Q S_dt^d$ has degree $Q$ and at most $m(m-1)+1$
real zeros, counted with multiplicity. All its zeros are real if and
only if $m=1$, or $m=2$ and $q\in\{2,3\}$.
\end{theorem}

\begin{proof}
By the binomial theorem the shifted polynomial is sparse,
\[
 R(z)=P(z-1)=\sum_{c\in\CO_m} w_c z^{X_c}.
\]
The possible exponents belong to $\{1,q,q^2,\ldots,q^{C_m}\}$.
Only the all-ones composition contributes to the leading term,
and only the one-part composition contributes to $z^1$.
Indeed combining any two positive parts increases the sum of their
triangular numbers. The coefficient of $z$ is $(-1)^{m-1}Q$, so
zero is a simple root.

Descartes' rule of signs gives at most $C_m$ positive roots of $R$
and at most $C_m$ positive roots of $R(-z)$, both counts including
multiplicity. Translation preserves the total number of real roots.
This proves the bound $2C_m+1$.

If $m\ge3$, then $Q\ge2^{C_m}>2C_m+1$, by induction from $C_m=3$.
For $m=2$ the degree exceeds the bound when $q\ge4$.
In the remaining cases $R(z)=z$ for $m=1$, and
$R(z)=z((q+1)z^{q-1}-q)$ for $m=2$. The latter splits over
the reals for both $q=2$ and $q=3$.
\end{proof}

For fixed $q$ the fraction of zeros that are real is therefore at
most $(m(m-1)+1)/q^{C_m}$, which tends to zero as $m$ grows.

\section{Formal verification}

The source archive includes a Lean 4.36.0 project with pinned
dependencies. Four declarations in the namespace
\texttt{Mathoverflow463166} state the results.
\begin{itemize}
\item \texttt{compositions\_log\_concave} preserves the statement
from Formal Conjectures~\cite{fc} for positive $m$ and prime powers.
\item \texttt{compositions\_strict} gives the support and ordinary
strict inequalities in Theorem~\ref{thm:main}.
\item \texttt{compositions\_ultra} gives~\eqref{eq:flat},
\eqref{eq:ulc} and the strict part of Proposition~\ref{prop:diff}.
\item \texttt{compositions\_real\_roots} states Theorem~\ref{thm:roots}
for the polynomial with coefficients $S_d$ cast from $\mathbf Q$
to $\mathbf R$. It counts roots with multiplicity.
\end{itemize}

For the signed count in~\eqref{eq:count}, Lean gets the parity
balance from $F_m(1)=0$ evaluated with the auxiliary base $q=0$.
At that base every $q$-factorial equals one. The identity in
Lemma~\ref{lem:start} at $x=1$ is polynomial after clearing
denominators and its cancellation proof works at zero.
For the real-root bound the formal proof uses the size of the support
and \href{https://github.com/leanprover-community/mathlib4/blob/fc4f59e577feb1a4956671bc04ac18aaaf8cd842/Mathlib/Algebra/Polynomial/RuleOfSigns.lean}{Mathlib's formalization of Descartes' rule of signs}.

Run \texttt{lake build Challenge Solution} and
\texttt{lake comparator -{}-paranoid}. The comparison targets in
\texttt{Challenge.lean} omit proofs by design. All four proofs in
\texttt{Solution.lean} use only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
An independent Python check groups terms by exponent and computes
the signed coefficients by a Gaussian binomial recurrence.
The formal proofs are independent of this numerical check.

\paragraph{Contributions.}
Dylan Souvage directed the project. OpenAI Codex developed the
argument, wrote the manuscript and Lean formalization, and ran
the verification and numerical checks.

\end{document}